\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Minimal denominators on conics and split tori over number fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Minimal denominators on conics\\and split tori over number fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct one computable localisation for detecting halting
on two families of conics, a cubic in three variables and a
quartic in four.
The split equations allow all but one coordinate to be
ordinary positive integers.
We prescribe the minimal common denominators by choosing
primes with simultaneous residue conditions in two quadratic fields.
Taking determinants preserves these denominators over every
number field up to an input-dependent degree bound.
On the definite conic each minimal denominator gives exactly
one point over every totally real field in that range.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
How many different primes must one invert to solve a particular
equation? Existence alone does not say which primes a solution
must use, or whether a field extension can replace one large
denominator by several smaller ones. We give the same answer
for two conics and a split torus. A solution may use extra
primes. Its denominator must be divisible by one on an
explicitly described list.

Poonen~\cite{Poonen03} established undecidability over some
localisations at sets of density one. Eisentr\"ager, Everest and
Shlapentokh~\cite{EES} studied complementary rings of number
fields using a rank-one hypothesis. Miller~\cite{RM19} used
splitting conditions on denominator primes in an analysis
of the complexity of rings of rationals. The constructions in
the companion manuscript~\cite{Comp124} use a residue condition
on a fixed conic. Here we prescribe complete sets of minimal
denominators, their prime multiplicities and the points above
them, with a common choice of primes in all three models.
The preprint of Sun and Xie~\cite{SX} treats unrestricted
integer unknowns in arity five and nonnegative unknowns in
arity four. The rings here invert infinitely many primes
in the undecidable examples. The passage back to ordinary
integers remains open in arities three and four.

\begin{figure}[ht]
\centering
\(\begin{tikzcd}[column sep=large,row sep=large]
 \text{lists of primes } T_i \arrow[r,"h_i\ \text{choices}"]&
 D=\prod_i\prod_{j=1}^{h_i}q_{ij} \arrow[d,"\text{rational points}"]\\
 \sum_{q\in T_i}m_q\ge d h_i \arrow[u,"\text{necessary}"']&
 \text{points over a degree }d\text{ field}\arrow[l,"\text{norm}"]
\end{tikzcd}\)
\caption{The forward construction allows repetition in each list.
The return argument counts the exponents \(m_q\) in the norm
of the denominator ideal. Equality at minimal \(D\) forces
the ideal itself to be generated by \(D\).}
\end{figure}

\subsection{Main results}
The tests are the equations \eqref{eq:litconic124f} and
\eqref{eq:litsplit124f} below. We use \(R_T=\Z[1/q:q\in T]\).
The input primes have the form \(p_e=1+B n_e\) with \(B=77^2\).
We put \(A_i=a_i^4\), where the \(a_i\) are the auxiliary
primes chosen before \eqref{eq:litsplit124f}. The two conics
use the fields \(K_+=\Q(\sqrt5)\) and \(K_-=\Q(\sqrt{-3})\)
and the translated norm coordinates of \eqref{eq:litconic124f}.
The computably enumerable lists \(W_{e,i}\) determine groups
\(T_i\) of allowed primes at each input. All solutions are
counted with respect to a single common denominator.
\begin{restated}{th:lit124f}

Let \(e\mapsto k_e\ge1\) be any total computable function.
Let \(W\) be any computably enumerable set of triples \((e,i,j)\)
with \(e,j\in\mathbb N\), \(1\le i\le k_e\), and put
\(W_{e,i}=\{j:(e,i,j)\in W\}\).
There are a computable increasing sequence of primes
\(p_e=1+Bn_e\) and a recursive set \(S\) of primes disjoint
from this sequence. Each triple \((e,i,j)\in W\) has a distinct
prime \(q_{e,i,j}\in S\), computable on the indicated domain.
These are all the primes of \(S\). Its counting function may be
bounded by any prescribed computable nondecreasing unbounded
function \(\mathbb N\to\mathbb N\).
For every \(T\subseteq S\), every input \(e\), and each of
\eqref{eq:litconic124f} and \eqref{eq:litsplit124f} at \(n=n_e\)
with \(k=k_e\), the following assertions hold.
\begin{enumerate}
\item The minimal denominators over \(R_T\) are exactly
\begin{equation*}
      D=\prod_{i=1}^k q_{e,i,j_i},
     \qquad j_i\in W_{e,i},\quad q_{e,i,j_i}\in T .
\end{equation*}
Every solution has denominator divisible by such a \(D\).
Thus all three tests have the same answer, including when
one of the displayed choices is impossible.
\item Each such \(D\) gives exactly one point on the split
hypersurface. Its coordinates are
\[
       X_i=(q_{e,i,j_i}-A_i)/p_e\in\Z_{>0},
       \qquad Y=1/D .
\]
On \(C_-\) it gives exactly one point, and on \(C_+\)
exactly one orbit in the coordinate \(pz-n\eta_+\) under the
ordinary norm-one units congruent to \(1\) modulo \(p_e\).
This last group is infinite cyclic.
\item The hypersurfaces are smooth and geometrically integral
over \(\Q\). They have a solution in \(\Z_\ell\) with a unit
partial derivative for every rational prime \(\ell\).
\end{enumerate}
For either conic, adjoining any set of primes inert in its own
quadratic field to \(T\) leaves the entire set of points unchanged.
Thus the two conic statements hold together after adjoining all
primes inert in both fields, a set of density \(1/4\).
\end{restated}

For prescribed positive integers \(h_i\) the refined statement
is as follows. Here \(T_i\) consists of the primes \(q_{e,i,j}\)
in \(T\) with \(j\in W_{e,i}\).
\begin{restated}{th:litmult124f}

One can replace the denominators in \eqref{eq:litmin124f} by
all products of \(h_i\) primes from \(T_i\) for each \(i\),
allowing repetitions. More precisely, for each of the three
equations these are exactly the minimal denominators, and
every solution has denominator divisible by one of them.
The uniqueness and orbit assertions on the two conics hold
at each such denominator. On the split hypersurface there
is exactly one point at each such denominator with the \(X_i\)
ordinary integers. It is the only point there if each
\(T_i\) contributes just one distinct prime to this denominator.
All other assertions about the support, local points and
geometric fibres remain valid. Inputs with different \(k_e\)
and different multiplicities, including those with all
multiplicities one, can be used together in this construction.
\end{restated}

Write \(B_{L,T}=\mathcal O_L[T^{-1}]\), let \(\mathfrak d(P)\)
be the ideal of algebraic integers clearing the coordinates
of \(P\), and let \(m_q(P)\) be the exponent of \(q\) in
its absolute norm.
\begin{restated}{th:uniform124}

Fix any computable degree bounds \(d_e\ge1\). The construction
of Theorem~\ref{th:litmult124f} can be made so that for every
input \(e\), every \(T\subseteq S\) and every number field
\(L\) of degree \(d\le d_e\), all three equations have the
following properties.
\begin{enumerate}
\item Every solution over \(B_{L,T}\) satisfies
\begin{equation*}
             \sum_{q\in T_i}m_q(P)\ge d h_i\qquad(1\le i\le k_e).
\end{equation*}
The minimal rational denominators are precisely the products
of \(h_i\) members of each \(T_i\), with repetition. At each
minimal denominator \(D\), every solution has
\(\mathfrak d(P)=D\mathcal O_L\).
If every \(T_i\) is nonempty then the least possible ideal
norm is \(\prod_i(\min T_i)^{dh_i}\).
\item At each minimal \(D\), the points of either conic form
a single orbit in \(u=pz-n\eta_\pm\) under the norm-one
units of \(\mathcal O_L\otimes_\Z\mathcal O_{K_\pm}\)
congruent to one modulo \(p=p_e\). For the definite conic
and totally real \(L\), the only point at \(D\) is the
rational point already constructed.
\end{enumerate}
The assertions on minimal denominators, ideal norms and
existence persist over every intermediate ring
\(R_T\subseteq R'\subseteq B_{L,T}\).
\end{restated}

The decision problem needs no restriction on denominators.
Corollary~\ref{cor:uniform124} gives the precise quantifiers.
For example, with \(a_1=2,a_2=3,a_3=5\) the two split
equations use the successive factors \(pX_1+16,pX_2+81\)
and then \(pX_3+625\), with a different index for each.
Only \(p\) varies once the arity is fixed.
\section[Minimal denominators on three tori]{The same minimal denominators on a Pell conic, a definite conic and a split torus}\label{sec:lit124f}

A point over a localisation of \(\Z\) uses only finitely many
inverted primes. Can an equation require many of them at once?
On a conic, Miller's splitting test~\cite[Lemma 2.4]{RM19}
detects a permissible prime for a nontrivial point. The congruence
conditions in the companion manuscript~\cite{Comp124} allow one to fix the
underlying curve. We now prescribe all minimal common denominators
in the divisibility order. Even on a fixed Pell conic there is
no constant bound for their numbers of distinct prime factors.
The same primes will give ordinary integral coordinates followed
by a single reciprocal on hypersurfaces in three and four variables.

Write \(R_T=\Z[1/q:q\in T]\) and let \(d(P)\) denote the least
positive integer clearing all coordinates of a rational point \(P\).
A denominator is minimal if no proper divisor occurs.
Put
\[
 K_+=\Q(\sqrt5),\qquad K_-=\Q(\sqrt{-3}),\qquad
 \theta_+=(1+\sqrt5)/2,\qquad \theta_-=(1+\sqrt{-3})/2 .
\]
We use the integral basis \(1,\theta_\pm\) and write a bar for
conjugation in either quadratic field. With \(B=77^2\), define
\[
 \beta_+=3+\theta_+,\qquad \beta_-=2+\theta_-,\qquad
 \tau_\pm=(\beta_\pm/\bar\beta_\pm)^2,\qquad
 \eta_\pm=B\tau_\pm .
\]
The norms of \(\beta_+,\beta_-\) are \(11,7\), respectively,
so both \(\eta_\pm\) are integral. For \(p=1+Bn\) use the
integer polynomial, with \(z=X+\theta_\pm Y\),
\begin{equation}\label{eq:litconic124f}
 C_\pm(n,X,Y)=p\,N(z)-n\,\operatorname{Tr}(\bar\eta_\pm z)+p-2 .
\end{equation}
Here \(N(z)=X^2+XY\mp Y^2\), and the norm and trace in each
equation refer to its own field. The identity
\[
       p\, C_\pm(n,X,Y)=N(pz-n\eta_\pm)-1
\]
will keep the integral model smooth even at the input prime.

Fix a computable sequence of distinct primes \(a_i\), \(i\ge1\),
other than \(7,11\), none splitting completely in
\(M=K_+K_-\). One may begin with \(2,3,5\) and continue with
new primes congruent to \(2\) modulo three, still excluding \(7,11\). Put \(A_i=a_i^4\).
For \(k\ge1\) the split equation is
\begin{equation}\label{eq:litsplit124f}
          Y\prod_{i=1}^k(pX_i+A_i)=1 .
\end{equation}
It has total degree \(k+1\) in the unknowns.

\begin{theorem}\label{th:lit124f}
Let \(e\mapsto k_e\ge1\) be any total computable function.
Let \(W\) be any computably enumerable set of triples \((e,i,j)\)
with \(e,j\in\mathbb N\), \(1\le i\le k_e\), and put
\(W_{e,i}=\{j:(e,i,j)\in W\}\).
There are a computable increasing sequence of primes
\(p_e=1+Bn_e\) and a recursive set \(S\) of primes disjoint
from this sequence. Each triple \((e,i,j)\in W\) has a distinct
prime \(q_{e,i,j}\in S\), computable on the indicated domain.
These are all the primes of \(S\). Its counting function may be
bounded by any prescribed computable nondecreasing unbounded
function \(\mathbb N\to\mathbb N\).
For every \(T\subseteq S\), every input \(e\), and each of
\eqref{eq:litconic124f} and \eqref{eq:litsplit124f} at \(n=n_e\)
with \(k=k_e\), the following assertions hold.
\begin{enumerate}
\item The minimal denominators over \(R_T\) are exactly
\begin{equation}\label{eq:litmin124f}
      D=\prod_{i=1}^k q_{e,i,j_i},
     \qquad j_i\in W_{e,i},\quad q_{e,i,j_i}\in T .
\end{equation}
Every solution has denominator divisible by such a \(D\).
Thus all three tests have the same answer, including when
one of the displayed choices is impossible.
\item Each such \(D\) gives exactly one point on the split
hypersurface. Its coordinates are
\[
       X_i=(q_{e,i,j_i}-A_i)/p_e\in\Z_{>0},
       \qquad Y=1/D .
\]
On \(C_-\) it gives exactly one point, and on \(C_+\)
exactly one orbit in the coordinate \(pz-n\eta_+\) under the
ordinary norm-one units congruent to \(1\) modulo \(p_e\).
This last group is infinite cyclic.
\item The hypersurfaces are smooth and geometrically integral
over \(\Q\). They have a solution in \(\Z_\ell\) with a unit
partial derivative for every rational prime \(\ell\).
\end{enumerate}
For either conic, adjoining any set of primes inert in its own
quadratic field to \(T\) leaves the entire set of points unchanged.
Thus the two conic statements hold together after adjoining all
primes inert in both fields, a set of density \(1/4\).
\end{theorem}

\subsection{Choosing the input primes}
When introducing input \(e\), write \(k=k_e\). Choose new
distinct primes \(r_i>\max(11,k+1)\) for \(1\le i\le k\),
avoiding \(a_1,\ldots,a_k\) and all previously used primes.
They may be taken arbitrarily large, with any additional
computable lower bound depending on \(e\). These auxiliary
choices depend on \(e\), but the polynomials
\(C_\pm\) and the sequence \((A_i)\) do not.
Fix integers \(b_i\) with
\begin{equation}\label{eq:idempotent124f}
 \sum_i b_i=1,\qquad b_i\equiv\delta_{ih}\pmod{r_h}
                    \quad(1\le i,h\le k).
\end{equation}
Indeed one may first solve the congruences and then change one
representative by a multiple of \(\prod_i r_i\).
At every prime \(p\) splitting completely
in \(M\) choose one projection of each norm-one group modulo
\(p\) to \(\mathbb F_p^\times\). The other projection gives
its inverse.

Suppose that finitely many output primes \(q\) have already
been chosen, all split completely in \(M\) and larger than
\(11\). With each such \(q\)
come elements \(\pi_{\pm,q}\) of norm \(q\) in the two quadratic
rings and \(\gamma_{\pm,q}=\pi_{\pm,q}/\bar\pi_{\pm,q}\).
We require a new \(p\) split completely in
\[
                M_0=M(\zeta_{B\prod_i r_i})
\]
with the following properties, for each \(i\).
Modulo \(p\), the three elements \(A_i,\tau_+,\tau_-\)
are not \(r_i\)-th powers. The elements \(A_h\) for \(h\ne i\),
all previous \(q,\gamma_{\pm,q}\), and the ordinary norm-one
units of both rings are \(r_i\)-th powers.

Here is a verification of compatibility. In
\(M_0^\times/(M_0^\times)^{r_i}\) the three specified classes
are linearly independent modulo the span of the classes required
to be powers. To see this, take valuations successively over
\(a_i,11,7\). In the corresponding base fields the nonzero
valuations in these three tests are \(4,\pm2,\pm2\).
In \(M_0\) they are multiplied by ramification indices prime to
\(r_i\). Indeed \(M\) is biquadratic, and the cyclotomic
part at \(7,11\) has indices \(42,110\), respectively.
All other classes in each test have valuation zero.

Adjoin \(r_i\)-th roots of this finite list, using generators
for the two unit groups. The extension over \(M_0\) is abelian
of exponent \(r_i\). The pairing of a Galois element with a
class \(v\) is the quotient of the image of an \(r_i\)-th root
of \(v\) by that root. This pairing is nondegenerate on both
sides by the definition of the extension and the fixed field
theorem. Hence there is an automorphism trivial on all the
prescribed roots except the three, and nontrivial on each
of these three. The extensions for different \(i\) have
pairwise coprime prime-power degrees and are jointly linearly
disjoint over \(M_0\). Their compositum is Galois over \(\Q\),
since rational conjugation preserves each list up to inversion
or products of unit generators. Chebotarev's theorem~\cite{TZ}
gives arbitrarily large \(p\) with the chosen Frobenius at some
prime above \(p\). Such a \(p\) splits in \(M_0\). The power
conditions follow by reduction, since all roots of unity in
question are in the residue field and the elements tested are
units there. Changing the projection only inverts a norm-one
element. These tests are finite and we can search for \(p\).

\subsection{One prime with three prescribed residues}
In processing an output we always use \(k_e,r_i,b_i\)
from the stage when its input \(e\) was introduced.
For a new output \((e,i,j)\) require at \(p=p_e\)
\begin{equation}\label{eq:litres124f}
   q\equiv A_i,\qquad
   \gamma_{+,q}\equiv\tau_+^{b_i},\qquad
   \gamma_{-,q}\equiv\tau_-^{b_i}\pmod p .
\end{equation}
At all previously introduced input primes other than \(p_e\)
require all three residues to be \(1\).
To do this with a single \(q\), use a principal prime of \(M\)
with generator \(\pi\) and put \(\pi_{\pm,q}=N_{M/K_\pm}\pi\).
The four residues of \(\pi\) at \(p_e\) can be displayed as
a two by two matrix, with rows indexed by the projections
of \(K_+\) and columns by those of \(K_-\).
Choose \(u,v\in\mathbb F_p^\times\) whose squares are the
designated projections of \(\tau_+^{b_i},\tau_-^{b_i}\).
They exist by the definition of \(\tau_\pm\). Prescribe the matrix
\[
            a_i\begin{pmatrix}uv&v^{-1}\\u^{-1}&1\end{pmatrix}.
\]
The product is \(A_i\), the ratio of the row products is
\(u^2\), and the ratio of the column products is \(v^2\).
At the other primes prescribe four entries equal to \(1\).

The Chinese remainder theorem gives an invertible residue
class of generators. By the ray class field theorem and
Chebotarev~\cite[Chapter V, \S\S1, 3]{MilneCFT}, \cite{TZ},
the ray class of the ideal of a representative contains a
positive density of prime ideals of \(M\). Discard those of
residue degree greater than one, which contribute
\(O(\sqrt X)\) up to norm \(X\). A remaining unramified prime
is principal with an integral generator in the chosen class,
and its rational prime norm \(q\) splits completely in \(M\).
The field \(M\) is totally imaginary, so \(N_{M/\Q}\pi=q\)
with positive sign. Exhaustive search for such a generator
terminates.

At stage \(s\) introduce \(p_s\) as above, then process all
as yet unprocessed triples seen in the first \(s\) enumeration
steps whose first index is at most \(s\).
Require each new prime of either kind to exceed \(2^s\),
all primes previously used and the auxiliary primes and
constants \(A_i\) for all inputs introduced so far.
At a later stage a new \(A_i\) can introduce no old output
prime as a factor, since every output prime splits completely
in \(M\) and no \(a_i\) does.
Choose the \(j\)-th output prime in chronological
order, counting from one, above a threshold at which the given
counting bound is at least \(j\). This proves the asserted
sparseness. It also gives a membership algorithm for \(S\)
which recovers the triple from each of its primes. Here and
below the construction works even when \(W\) is finite.

\subsection{The denominator calculation}
\begin{proof}[Proof of Theorem~\ref{th:lit124f}]
Fix \(e\), write \(k=k_e\), and use the primes and
integers \(r_i,b_i\) chosen at that input.
Fix \(p=p_e\) and \(n=n_e\).
For a conic, \(u=pz-n\eta_\pm\) identifies solutions with
norm-one elements in \(\mathcal O_{K_\pm}[T^{-1}]\)
reducing to \(\tau_\pm\) modulo \(p\). In fact
\(-n\eta_\pm=(1-p)\tau_\pm\), and reduction has kernel
\(p\mathcal O_{K_\pm}[T^{-1}]\). Since \(p\notin T\),
the least denominators of \(z\) and \(u\) are equal.
The valuations at conjugate primes of a norm-one element
are opposite. Primes fixed by conjugation have valuation
zero. The elements \(\pi_{\pm,q}\) generate one prime above
each \(q\in T\), whence
\[
 u=\epsilon\prod_{q\in T}\gamma_{\pm,q}^{\,v_q},
       \qquad d(X,Y)=\prod_{q\in T}q^{|v_q|}
\]
with finitely supported integers \(v_q\) and an ordinary
norm-one unit \(\epsilon\). This also shows why adding inert
primes cannot introduce any new points. Inert primes do not
include \(p\), and the density assertions follow from the
biquadratic extension \(M/\Q\).

For \(1\le i\le k\) write \(T_i=\{q_{e,i,j}\in T:j\in W_{e,i}\}\).
Reduce the product expression in
\(\mathbb F_p^\times/(\mathbb F_p^\times)^{r_i}\).
The class of \(\tau_\pm\) has order \(r_i\). Primes chosen
before \(p\) contribute trivially by the input prime tests,
and later primes for other inputs contribute trivially by
the ray conditions. Thus \eqref{eq:idempotent124f}
and \eqref{eq:litres124f} give
\begin{equation}\label{eq:litmass124f}
                     \sum_{q\in T_i}v_q\equiv1\pmod{r_i}.
\end{equation}
At least one prime from each \(T_i\) occurs. Conversely
choose \(q_i\in T_i\) for every \(i\). The product of the
\(\gamma_{\pm,q_i}\) reduces to \(\tau_\pm\) because
\(\sum b_i=1\) in \(\Z\). Its denominator is \(D=\prod q_i\).
At that denominator \eqref{eq:litmass124f} forces every
chosen exponent to be \(1\), leaving precisely the ordinary
norm-one units reducing to \(1\). In \(K_-\) the six units
reduce injectively since \(p>3\). In \(K_+\) the kernel is
of finite index in the norm-one unit group of rank one and
contains no nontrivial torsion.

For the split equation put \(u_h=pX_h+A_h\). The \(u_h\)
are \(T\)-units reducing to \(A_h\) at \(p\), with
\(Y=(\prod_h u_h)^{-1}\). Write \(v_{q,h}=\operatorname{ord}_q u_h\).
Reduction in the same power quotients gives
\[
          \sum_{q\in T_i}v_{q,h}\equiv\delta_{ih}\pmod{r_i}.
\]
Indeed the sign is an \(r_i\)-th power and only the primes
in \(T_i\) have nontrivial class, equal to that of \(A_i\).
At each \(q\in T\) the exact exponent in the common denominator is
\begin{equation}\label{eq:litexp124f}
       d_q=\max\left(0,\ -v_{q,1},\ldots,-v_{q,k},\
                              \sum_h v_{q,h}\right).
\end{equation}
In particular \(d_q=0\) forces the entire row to be zero.
This proves the same divisibility requirement as on the conics.
For \(D=\prod_i q_i\) as above, taking \(u_i=q_i\) works.
At this denominator each nonzero row has entries at least
\(-1\) and row sum at most one, so each entry is at most \(k\).
The congruences and \(r_i>k+1\) force \(v_{q_i,h}=\delta_{ih}\).
The signs are then positive by reduction modulo \(p>2\).
This proves uniqueness. Our lower bound on the output primes
includes the constants \(A_i\), so the \(X_i\) are positive.

Over \(\Q\) the norm-one equations are smooth geometrically
integral conics, and the split equation is a split torus
in the \(u_h\). For the latter, at primes \(\ell\ne p\)
take \(u_h=1\), and at \(p\) take \(X_h=0\) and solve for \(Y\).
Its partial derivative in \(Y\) is a unit. For a conic at
\(\ell\ne p\) take \(u=1\), where the norm differential in
the integral basis has coefficients \(2,1\).
At \(p\) take \(z=\tau_\pm\) in the local ring, giving
\(u=\tau_\pm\). The derivative in \eqref{eq:litconic124f}
modulo \(p\) is the linear form
\(-n\operatorname{Tr}(\bar\eta_\pm\,dz)\), which is nonzero
by the perfect trace pairing there. This proves all claims.
\end{proof}

\section{Ordinary coordinates and multiplicities}
Write \(\Omega(d)\) for the number of prime factors of
\(d>0\) counted with multiplicity. Put \(k=k_e\).
Under the bound \(\Omega(d)\le k\),
the exact number of points on the split equation and on the
definite conic is the cardinality of the Cartesian product of
the \(k\) lists of available outputs. For instance, taking
the first list to be an arbitrary computably enumerable
family and the others to be singletons gives exact counts
on a cubic in three unknowns and a quartic in four. The
solubility equivalence holds even without the bound.
Without it the total number of points in a nonempty fibre
is infinite, as is seen by taking powers congruent to one
modulo \(p-1\) of a unit of infinite order in a solution.

One can instead require a single prime power, keeping the
first coordinates ordinary. We state the version in which
even the number of occurrences of the prime is prescribed.

\begin{corollary}\label{cor:lit124f}
Fix positive integers \(h_1,\ldots,h_s\), write \(H=\sum_j h_j\),
and let \(W_e\) be a uniformly computably enumerable family
of subsets of \(\mathbb N\). On inputs having \(k_e=1\),
\(a_1=2\), \(W_{e,1}=W_e\), choose \(r_1>sH+H+1\).
For every \(T\subseteq S\) the hypersurface
\begin{equation}\label{eq:litpower124f}
                  Y\prod_{j=1}^s(p_e X_j+16^{h_j})=1
\end{equation}
has a point over \(R_T\) if and only if some \(q=q_{e,1,j'}\)
belongs to \(T\). The points whose common denominator divides
a power of a single prime of exponent at most \(H\) are
precisely
\[
              X_j=(q^{h_j}-16^{h_j})/p_e,\qquad Y=q^{-H}
\]
for these primes \(q\). If there is just one available
output prime \(q\) for this input, then \(q^H\) divides
the common denominator of \emph{every} solution.
\end{corollary}
\begin{proof}
In the notation of \eqref{eq:litexp124f}, with \(s\)
columns, the sum of the \(j\)-th column over the output
primes for \(e\) is \(h_j\) modulo \(r_1\). At least one
such prime occurs. If there is only one such prime in the
support of a solution, and its denominator exponent is at
most \(H\), each entry of its row lies in \([-H,sH]\).
The congruences force the row to be \((h_1,\ldots,h_s)\),
so the denominator exponent is exactly \(H\). When no
other prime occurs the signs follow from reduction modulo
\(p_e\), giving the asserted formula. Conversely the formula
works at each indicated prime and gives ordinary positive
\(X_j\), since \(q>16\).
\end{proof}

In particular these conclusions hold on the inputs with
\(k_e=1\) in a single universal enumeration. An input can
also specify the finite list of weight vectors for which
to choose \(r_1\) large enough.
For \(s=2,3\) with all weights one this gives the powers two
and three, respectively. The restriction is a condition on
the witnesses, and the support was constructed for the
enumeration. This does not give undecidability over a
localisation at finitely many primes or over \(\Z\).

\subsection{Prescribing multiplicities on the same conics}

A further choice in the construction permits repeated factors.
The polynomials and the ordinary unit groups stay fixed.
For each input \(e\) let \(h_i=h_{e,i}\ge1\), \(1\le i\le k=k_e\),
be computable positive integers, and set \(H=\sum_i h_i\).

\begin{theorem}\label{th:litmult124f}
One can replace the denominators in \eqref{eq:litmin124f} by
all products of \(h_i\) primes from \(T_i\) for each \(i\),
allowing repetitions. More precisely, for each of the three
equations these are exactly the minimal denominators, and
every solution has denominator divisible by one of them.
The uniqueness and orbit assertions on the two conics hold
at each such denominator. On the split hypersurface there
is exactly one point at each such denominator with the \(X_i\)
ordinary integers. It is the only point there if each
\(T_i\) contributes just one distinct prime to this denominator.
All other assertions about the support, local points and
geometric fibres remain valid. Inputs with different \(k_e\)
and different multiplicities, including those with all
multiplicities one, can be used together in this construction.
\end{theorem}
\begin{proof}
Choose every \(r_i>(k+1)H+11\) also larger than all \(a_i\)
at this input. Require \(p\) to split completely in the
extension of \(M_0\) obtained by adjoining roots of unity
of order \(2\prod_i h_i\), all \(h_i\)-th roots of \(a_i\),
and all \(2h_i\)-th roots of both \(\tau_\pm\) for every \(i\).
The extension is Galois over \(\Q\) because the conjugates
of the \(\tau_\pm\) are their inverses. Its relative degree
over \(M_0\) has no prime divisor as large as any \(r_i\).
The valuation argument and the Frobenius choice therefore
hold over this enlarged base as well. In particular, the
\(A_i,\tau_\pm\) still give the three nonzero classes required
for \(r_i\).

In \(\mathbb F_p\) take \(c_i^{h_i}=a_i\), and in each
norm-one residue group take a square \(w_{\pm,i}\)
with \(w_{\pm,i}^{h_i}=\tau_\pm\), by choosing a \(2h_i\)-th
root in the selected projection and using the inverse in
the other. Replace \eqref{eq:litres124f} by
\[
 q\equiv c_i^4,\qquad
 \gamma_{\pm,q}\equiv w_{\pm,i}^{b_i}\pmod p.
\]
The matrix construction applies with scalar \(c_i\).
At all other previously introduced inputs use the original
all-one prescription. The ordinary conditions on the sizes
of new primes are unchanged.

On the conics, reduction at \(p\) gives
\[
               \sum_{q\in T_i} v_q\equiv h_i\pmod{r_i}.
\]
Indeed raising each new residue for index \(j\) to \(h_j\)
gives the original prescription, and \(h_j\) is prime to
all \(r_i\). Thus \(\sum_{q\in T_i}|v_q|\ge h_i\), with
all signs positive at equality for the nonzero terms.
Conversely any multiset of \(h_i\) primes in each \(T_i\)
gives the required residue by multiplying the corresponding
generators with these multiplicities. As before, the only
freedom left at this denominator is in the kernel on
ordinary units.

On the split hypersurface the column congruences become
\[
           \sum_{q\in T_i}v_{q,j}\equiv h_i\delta_{ij}
                             \pmod{r_i}.
\]
Put \(d_i'=\sum_{q\in T_i} d_q\), using \eqref{eq:litexp124f}.
The sum of all entries over these rows belongs to
\([-kd_i',d_i']\) and is \(h_i\) modulo \(r_i\), forcing
\(d_i'\ge h_i\). At any proposed minimal denominator take
\(u_i\) to be the product of its \(h_i\) primes from \(T_i\),
with repetitions. Then \(u_i\equiv A_i\pmod p\) gives a
solution with \(X_i\in\Z_{>0}\). This proves the denominator
assertions. For any solution there, the sum of each column
over \(T_i\) lies in \([-h_i,kh_i]\), so its congruence
determines it exactly. If all \(X_j\) are ordinary integers,
all entries are nonnegative. Thus the rows for \(T_i\)
have only column \(i\) nonzero and that entry equals the
denominator exponent. The same conclusion follows without
the nonnegativity condition when there is just one nonzero
row for each \(T_i\). In either case reduction at \(p\)
fixes the signs.

More generally the entire split fibre at a minimal denominator
can be counted. For every \(i\), take the finite matrix
\((v_{q,j})\) with rows indexed by the primes \(q\in T_i\)
dividing that denominator. Its column sums are \(h_i\delta_{ij}\).
Its row sums equal \(d_q\), since they are bounded above
by \(d_q\) and sum to \(h_i\). Its entries are at least \(-d_q\).
Conversely every family of integer matrices with these bounds
and margins gives exactly one point. Take \(u_j=\prod_q q^{v_{q,j}}\).
The common residues \(c_i^4\) in each row group give the
required \(A_j\) modulo \(p\), so no negative sign is possible,
and \eqref{eq:litexp124f} gives the required denominator.
\end{proof}

For example, take a universal enumeration and reserve inputs
with exactly one output in each of \(k_e\) sets if the
specified program halts, and none otherwise. On these
inputs even the least denominator under divisibility is
well defined in every soluble case. Its prime exponents
can be any prescribed computable list. On the fixed definite
conic there is exactly one point at that denominator, and
on the fixed Pell conic there is one ordinary unit orbit.
This supplies no computable upper bound for the size of the
required primes on positive inputs. Such a bound would let
one inspect the finitely many candidate primes, recover their
triples by the membership algorithm, and decide halting.

\begin{example}
For a single input with two lists in Theorem~\ref{th:lit124f}, take
\[
 (a_1,a_2)=(127,173),\qquad (r_1,r_2)=(13,17),\qquad
 (b_1,b_2)=(-51,52).
\]
The prime \(p=25747571851\) gives \(n=4342650\).
The two roots representing the chosen projections of
\(\theta_+,\theta_-\) are \(12391886092\) and \(7105783375\).
The check in \path{verification124/lit124.py} evaluates the residue matrix at these
projections, lifts two generators in the integral basis of
the biquadratic field and certifies their prime norms by
the Lucas criterion. Serving the second list first makes the
output primes increasing. It then checks the common denominator
and substitutes the points in all three models, using only
integer arithmetic.
\end{example}
\section[Denominators after field extension]{Minimal denominators after extension of the coefficient field}
\label{sec:uniform124}

Passing to a number field can split a denominator prime into
many factors. A lower bound on the number of rational primes
in the support alone does not determine their multiplicities.
Instead we count the local denominator exponents with residue
degrees as weights. The same input works simultaneously over
all fields up to a prescribed degree, including fields ramified
at the primes being tested.

For a number field \(L\) of degree \(d\) put
\(B_{L,T}=\mathcal O_L[1/q:q\in T]\). For a point \(P\in L^s\)
define
\[
 \mathfrak d(P)=\{a\in\mathcal O_L:aP\in\mathcal O_L^s\},
 \quad D(P)=\min(\mathfrak d(P)\cap\Z_{>0}),\quad
 m_q(P)=v_q\big(\operatorname{Norm}_{L/\Q}\mathfrak d(P)\big).
\]
Here the norm of the ideal is its positive index.
Use \(T_i=\{q_{e,i,j}\in T:j\in W_{e,i}\}\) as before.
All minimality assertions below concern divisibility of
the rational integer \(D(P)\).

\begin{theorem}\label{th:uniform124}
Fix any computable degree bounds \(d_e\ge1\). The construction
of Theorem~\ref{th:litmult124f} can be made so that for every
input \(e\), every \(T\subseteq S\) and every number field
\(L\) of degree \(d\le d_e\), all three equations have the
following properties.
\begin{enumerate}
\item Every solution over \(B_{L,T}\) satisfies
\begin{equation}\label{eq:mass124}
             \sum_{q\in T_i}m_q(P)\ge d h_i\qquad(1\le i\le k_e).
\end{equation}
The minimal rational denominators are precisely the products
of \(h_i\) members of each \(T_i\), with repetition. At each
minimal denominator \(D\), every solution has
\(\mathfrak d(P)=D\mathcal O_L\).
If every \(T_i\) is nonempty then the least possible ideal
norm is \(\prod_i(\min T_i)^{dh_i}\).
\item At each minimal \(D\), the points of either conic form
a single orbit in \(u=pz-n\eta_\pm\) under the norm-one
units of \(\mathcal O_L\otimes_\Z\mathcal O_{K_\pm}\)
congruent to one modulo \(p=p_e\). For the definite conic
and totally real \(L\), the only point at \(D\) is the
rational point already constructed.
\end{enumerate}
The assertions on minimal denominators, ideal norms and
existence persist over every intermediate ring
\(R_T\subseteq R'\subseteq B_{L,T}\).
\end{theorem}

\begin{example}
For a cubic field, take two nonempty sets with least
primes \(q_1,q_2\) and \(h_1=2,h_2=1\).
The least ideal norm is \(q_1^6q_2^3\).
For example, if \(q_1\) has a prime of ramification index
two and a second of index one, both of residue degree one,
their local denominator exponents at \(D=q_1^2q_2\) must
be four and two. Together they account for the full six.
\end{example}

\subsection{The determinant and the local denominator}
\begin{proof}[Proof of Theorem~\ref{th:uniform124}]
In the construction take all \(r_i>(k+1)d_e H+11\), with
\(k=k_e,\ H=\sum h_i\), and still larger than all current
\(a_i\). The input and output searches are otherwise unchanged.
At \(\mathfrak q\mid q\) put \(n_{\mathfrak q}=v_{\mathfrak q}
(\mathfrak d(P))\), with valuation one on a local uniformiser.
Write \(f_{\mathfrak q},e_{\mathfrak q}\) for the residue degree
and ramification index. Then
\begin{equation}\label{eq:localmass124}
 m_q=\sum_{\mathfrak q\mid q} f_{\mathfrak q}n_{\mathfrak q},
 \qquad n_{\mathfrak q}\le e_{\mathfrak q}v_q(D(P)),
 \qquad m_q\le d\,v_q(D(P)).
\end{equation}
The last inequality uses \(\sum e_{\mathfrak q}f_{\mathfrak q}=d\).

For a conic put \(\mathcal B=\mathcal O_L\otimes_\Z
\mathcal O_{K_\pm}\), using the basis \(1,\theta_\pm\)
over \(\mathcal O_L\). The involution acts on the second
factor only. Multiplication by \(u\) on \(\mathcal B[T^{-1}]\)
has determinant \(U\) over \(\mathcal O_{K_\pm}[T^{-1}]\),
since the module is free of rank \(d\) over this ring.
As \(u\bar u=1\), the determinant satisfies \(U\bar U=1\).
Also \(U\equiv\tau_\pm^d\bmod p\), even if \(p\) ramifies
in \(L\), by reduction of the determinant of a scalar.
Thus \(U\) has the earlier decomposition into an ordinary
unit and \(\prod\gamma_{\pm,q}^{v_q}\). The argument of
Theorem~\ref{th:litmult124f} gives
\[
            \sum_{q\in T_i}v_q\equiv dh_i\bmod r_i .
\]
For \(q\in T\) the quadratic factor is split over \(\Z_q\).
Under its two projections \(u\) has entries \(y,y^{-1}\)
over \(L\otimes\Q_q\), taking the first projection at the prime
generated by \(\pi_{\pm,q}\). The change from the two coordinates
of \(z\) to these entries is integral affine invertible at \(q\),
since \(q\ne p\) and the integral basis splits with unit
determinant. Hence
\[
 n_{\mathfrak q}=|v_{\mathfrak q}(y)|,\qquad
 v_q=\sum_{\mathfrak q\mid q}f_{\mathfrak q}v_{\mathfrak q}(y).
\]
The determinant here is the usual field norm on the first
projection. Consequently \(|v_q|\le m_q\).
Since \(0<dh_i<r_i/2\), this proves \eqref{eq:mass124}.

On the split hypersurface take \(U_j=N_{L/\Q}(pX_j+A_j)\),
a \(T\)-unit with residue \(A_j^d\bmod p\). If
\(v_{q,j}=v_q(U_j)\), the earlier column test gives
\[
            \sum_{q\in T_i}v_{q,j}\equiv dh_i\delta_{ij}
                      \bmod r_i .
\]
Locally each valuation of \(pX_j+A_j\) is at least
\(-n_{\mathfrak q}\), and the sum over \(j\) is at most
\(n_{\mathfrak q}\) because its negative is the valuation of
the last coordinate. Thus, with \(M_i=\sum_{q\in T_i}m_q\),
the sum of all the column totals lies in \([-kM_i,M_i]\)
and is \(dh_i\bmod r_i\). If \(M_i<dh_i\), the interval
lies strictly between \(dh_i-r_i\) and \(dh_i\).
This proves \eqref{eq:mass124} for the third equation.

By \eqref{eq:localmass124}, \(D(P)\) contains at least
\(h_i\) prime factors from each \(T_i\), counted with
multiplicity. Every proposed minimal denominator is attained
over \(R_T\), proving minimality and the assertion for
intermediate rings. At such a denominator equality is forced
in \eqref{eq:mass124} and in every local inequality of
\eqref{eq:localmass124}. This gives the claimed ideal.
The norm bound follows by using \(q\ge\min T_i\) separately
in each list. The rational solution with these least primes
attains it.

For either conic at a minimal denominator we also have
\(\sum_{q\in T_i}v_q=dh_i\), since the total is in
\([-dh_i,dh_i]\). Thus every valuation of the first
projection is \(e_{\mathfrak q}v_q(D)\), with positive
sign whenever it is nonzero. These agree exactly with the
valuations of the rational solution at \(D\).
The quotient of the two values of \(u\) is therefore
an ordinary unit of \(\mathcal B\) at each \(q\in T\).
Away from \(T\) it is already a unit in this order, since
the inverse is conjugation. Intersecting gives an ordinary
norm-one unit in \(\mathcal B\), congruent to one modulo \(p\).
Conversely each such unit preserves the congruence, and
multiplication and its inverse are integral on the coordinate
lattice at \(q\in T\). It therefore preserves \(D\).

For \(K_-\) and totally real \(L\), the tensor product embeds
in the field \(L(\sqrt{-3})\) and each complex conjugate of
a norm-one unit has absolute value one. If the unit is
\(1+p\beta\), all conjugates of the algebraic integer
\(\beta\) have absolute value at most \(2/p<1\). Its integer
norm forces \(\beta=0\). This proves the last assertion.
\end{proof}

\subsection{A single localisation in arities three and four}
\begin{corollary}\label{cor:uniform124}
One can choose a single recursive set \(S\) satisfying the
prescribed sparseness bound, and a single computable sequence
of input primes, for which the following problems are
computably enumerable complete over each fixed number field
\(L\). Use coefficients in \(\Z\) and variables in
\(\mathcal O_L[S^{-1}]\).
\begin{enumerate}
\item Solubility for either family of plane conics
\eqref{eq:litconic124f}.
\item Solubility for the cubic and quartic in
\eqref{eq:litsplit124f} with \(k=2,3\), respectively,
even when the first \(k\) coordinates must be positive
ordinary integers.
\end{enumerate}
In the reduction for degree \(d\) one may prescribe the
multiplicities in the least denominator as any computable
positive list of the given length. For the conics even the
length may be prescribed as a computable function of the
input. The answers require no bound or minimality promise
on the witnesses.
\end{corollary}
\begin{proof}
Use an effective enumeration of records containing a degree
bound, a nonempty finite list of positive multiplicities and
a program index. Enumerate exactly one output in each slot
if the program halts, and no outputs otherwise. Apply
Theorem~\ref{th:uniform124} once to this enumeration.
For an instance choose the record with the desired data and
a degree bound at least \([L:\Q]\). Necessity holds over the
whole localisation. The rational witnesses prove sufficiency
with the first coordinates positive integers in the split
case. Conversely all these solubility sets are computably
enumerable by listing integral basis coordinates with
allowed denominators. This gives many-one completeness.
\end{proof}

The degree bound is supplied to the reduction, not to the
equation as an extra unknown. The construction uses infinitely
many denominator primes. The script \path{verification124/uniform124.py} checks finite local valuation profiles. No conclusion about solubility over
\(\Z\) or a fixed finite localisation follows.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}